\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=1in,bottom=1in,headsep=.19in]{geometry}
\usepackage{amsmath,amssymb,amsthm,libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},
 pdftitle={A tripod gap in the cut cone on two metric stars},
 pdfsubject={Tripod domination for seven points on two metric stars},
 pdfkeywords={cut cone, tripod, CAT(0), graph tensors, shared prices}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\mathsf T}
\newcommand{\cat}{\mathrm{CAT}(0)}
\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiter}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapdelimiter{parenleft}{0028}\mapdelimiter{parenright}{0029}
  \mapdelimiter{bracketleft}{005B}\mapdelimiter{bracketright}{005D}
  \mapdelimiter{braceleft}{007B}\mapdelimiter{braceright}{007D}
  \mapdelimiter{floorleft}{230A}\mapdelimiter{floorright}{230B}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationtext.1}{2211}
\fi
\allowdisplaybreaks[1]
\begin{document}
\title[A tripod gap on two metric stars]{A tripod gap in the cut cone on two metric stars}
\author{Josh Winters}
\address{FriendMachine}
\date{31 December 2026}
\subjclass[2020]{Primary 51K05. Secondary 05C12, 15A69, 52B12.}
\keywords{Cut cone, tripod, CAT(0) space, graph tensor, shared price}

\begin{abstract}
Seven points in the $\ell_2$ product of a three-ray star and a
four-ray star have a distance matrix $D$ in the cut cone.
For any distance table $T$ let $Z(T)$ be twice the maximum
expected distance of two independent draws from a common law.
Every entrywise dominating sum of tripods costs strictly more
than $Z(D)$ when each tripod is priced at its own maximum.
We give positive rational edge weights certifying this gap
and an explicit cut decomposition. No single law used for
both draws dominates the normalized graph on all cuts at once.
Two different laws can do so. Under explicit assumptions on
marginal prices, a transfer from one site to four others gives
a shared price strictly above the normalized graph score.
We do not assert a spectral realization.
\end{abstract}
\maketitle

\section{The two comparisons}

Let $V$ be a finite set with probability simplex $\Delta_V$.
For a pseudometric $D$ on $V$ put
\[
 Z(D)=\max_{q\in\Delta_V}2q^\tr Dq.
\]
A \emph{tripod} is a pseudometric with at most three distinct sites
after labels at distance zero are identified. Set
\[
 H(D)=\inf\left\{\sum_\nu Z(T_\nu)\ \middle|\
   T_\nu\text{ tripods},\quad\sum_\nu T_\nu\ge D\right\},
\]
where the sums are finite and the inequality is entrywise.
Testing the same law in every term shows $H(D)\ge Z(D)$.
For nonnegative edge weights $W$ define
\[
 W\cdot D=\sum_{i<j}W_{ij}D_{ij},\qquad
 L_3(W)=\max\{W\cdot T:T\text{ a tripod},\ Z(T)\le1\}.
\]
This maximum exists since testing equal masses at the ends of
an edge gives $T_{ij}\le Z(T)$ and the feasible set is a finite union of closed bounded sets,
one for each partition into at most three blocks.
For each $W\ne0$ the value is positive by a cut separating the
ends of a positive edge. Scoring any cover term by term gives
\begin{equation}\label{eq:dual}
                     W\cdot D\le L_3(W)H(D).
\end{equation}

Zhou~\cite[Problem~8.2]{Zhou} asks whether merging vertices into
at most three blocks suffices to recover the asymptotic rank
exponent of every nonnegatively weighted graph tensor over every
field. We use the metric formulation of the three-block value
in Wang, Cao, Li and Gao~\cite[(2.6)--(2.7)]{Wang}.
Their Theorem~4 gives $W\cdot D\le L_3(W)Z(D)$ for a sum of
two tree pseudometrics. Their \S9.2 describes a gap in an
$\ell_2$ product of trees, where one takes the square root of
the sum of squared distances. We ask what happens if this
product distance is itself a nonnegative sum of cuts.

Bronder~\cite{Bronder} studies a different seven-vertex example,
the disconnected graph $K_4\sqcup K_3$, using a Euclidean cone
to separate the $\cat$ and three-block values. Our question
requires simultaneous membership in the cut cone and a product
of two stars, and our separating graph has every edge positive.

Write $\delta_S(i,j)=|\one_S(i)-\one_S(j)|$. The cut cone
consists of all nonnegative linear combinations of the
$\delta_S$~\cite{Deza}. Its generators are already tripods.
The issue is the total cost of the summands.

\begin{theorem}\label{thm:gap}
There is a seven-point metric $D$ in the cut cone that embeds
isometrically in the $\ell_2$ product of two metric stars with
three and four rays, respectively. There are strictly positive
rational weights $W$ satisfying
\[
 Z(D)<52.00763<52.008<\frac{W\cdot D}{L_3(W)}\le H(D),
 \qquad \frac{W\cdot D}{L_3(W)}<52.0102 .
\]
\end{theorem}

The certified relative separation $H(D)/Z(D)-1$ is greater
than $7\cdot10^{-6}$ by these bounds.
In particular the metric $D/Z(D)$ admits no entrywise majorant
in the convex hull of tripods of cost at most one. There is also
a consequence for cuts of the graph. Put $c(S)=W\cdot\delta_S$
and $q(S)=\sum_{i\in S}q_i$. No single law $q$ satisfies
\[
              c(S)/L_3(W)\le4q(S)(1-q(S))\qquad(S\subseteq V).
\]
Indeed the right side equals $2q^\tr\delta_S q$. Summing with
the coefficients of a cut representation would give
$W\cdot D/L_3(W)\le 2q^\tr Dq\le Z(D)$.

Theorem~\ref{thm:gap} concerns distances alone. In a spectral
application the entries would be prices of pairwise wires and
one would also have a price $P$ for a single label shared by
all sites, in the same units. For $P>0$ the normalized wire
table is $D/P$. By a violation for this pair we mean that its
score $W\cdot D/P$ exceeds the three-block value $L_3(W)$.
Section~\ref{sec:prices} gives explicit additional hypotheses
under which $P>52.0107$ for this $D$. We assume no spectral
realization of the configuration.

\section{A metric with two descriptions}\label{sec:metric}

A metric star has rays joined at their origins. Write $(k,r)$
for distance $r$ along ray $k$ and $o$ for the common origin.
The distance is the absolute difference of the radii on one
ray and their sum on distinct rays. On $V=\{0,\ldots,6\}$
use the following coordinates.
\[
\begin{array}{c@{\qquad}cc}
\toprule
 i&\text{First star}&\text{Second star}\\
\midrule
0&(1,12)&o\\
1&(2,12)&o\\
2&(3,30)&(4,16)\\
3,4,5&o&(1,11),(2,11),(3,11)\ \text{respectively}\\
6&(3,22)&o\\
\bottomrule
\end{array}
\]
Let $D$ be the $\ell_2$ product distance. For context, the ambient product
is $\cat$. Indeed for the midpoint $m$ of $x,y$ in a tree,
\[
 d(z,m)^2\le \tfrac12 d(z,x)^2+\tfrac12 d(z,y)^2
                       -\tfrac14 d(x,y)^2.
\]
To see this, project $z$ onto the segment and write $h$ for
the distance to the projection and $s$ for its distance along
the segment from $m$. With $a=d(x,y)/2$ the right side is
$h^2+2ha+s^2\ge(h+s)^2$ since $s\le a$. Adding the inequalities gives
the same midpoint characterization of $\cat$ in the geodesic
product. Midpoints are uniquely determined coordinatewise
by equality in the Euclidean triangle inequality for the two
vectors of coordinate distances. Indeed, by bisection
and continuity the squared distance to a point at fraction $t$
along a segment is bounded by the linear interpolation of the
endpoint squares minus $t(1-t)$ times the squared segment length.
This is the Euclidean comparison formula. Applying it first from
a vertex to the opposite side, then from that side to another side
gives triangle comparison. Only the explicit cut decomposition
below is used to deduce negative type.

Put $A=\{0,1\}$, $J=\{2\}$, $L=\{3,4,5\}$ and $C=\{6\}$.
Fix the following order on pair types. The last row will be
used to construct the graph.
\begin{equation}\label{eq:types}
\begin{array}{c@{\quad}rrrrrrrr}
\toprule
 &AA&AJ&AL&AC&JL&JC&LL&LC\\
\midrule
 D_{ij}^2&576&2020&265&1156&1629&320&484&605\\
 B_{ij}&5&-8&-5&8&8&-8&5&-8\\
\bottomrule
\end{array}
\end{equation}
Write $d$ for the column of eight square roots from the first
row of data. For example, $D_{26}^2=(30-22)^2+16^2$.

\subsection*{Cut coefficients}
Record a subset $S$ by the four digits
$(|S\cap A|,|S\cap J|,|S\cap L|,|S\cap C|)$.
For each of the following types take the uniform average of
$\delta_S$ over all subsets of that type.
\[
          0011,\quad0021,\quad0100,\quad0101,\quad
          0111,\quad1000,\quad1010,\quad1031.
\]
Let $M$ have these averages as columns in the pair order
of~\eqref{eq:types}. If the counts in two different groups
of sizes $m,n$ are $a,b$, the corresponding entry is
$a/m+b/n-2ab/(mn)$. Within one group it is
$2a(m-a)/(m(m-1))$, by sampling two different labels.
With these entries multiplication gives $MU=4I$ for
\[
 U=\begin{pmatrix}
 3&0&-12&6&-3&3&3&-3\\
 -6&0&24&-12&0&0&-6&12\\
 -3&4&12&-10&-3&3&-3&9\\
 -2&0&12&-8&0&0&-6&12\\
 3&0&-24&18&3&-3&9&-21\\
 -2&4&12&-4&-6&2&-6&6\\
 0&0&12&-12&0&0&0&12\\
 6&-4&-24&16&6&-2&6&-18
 \end{pmatrix}.
\]
Thus the desired coefficients on the eight averages are $Ud/4$.

For this and all subsequent arithmetic put $K=10^9$ and write
$\operatorname{isqrt}(b)=\lfloor\sqrt b\rfloor$ for integers
$b\ge0$. Set $a_j=\operatorname{isqrt}(K^2d_j^2)$, so that
$a_j/K\le d_j<(a_j+1)/K$. In order, the integers are
\[
\begin{array}{rrrr}
24000000000&44944410108&16278820596&34000000000\\
40360872141&17888543819&22000000000&24596747752 .
\end{array}
\]
A lower bound for $K(Ud)_i$ is
$\sum_j U_{ij}a_j+\sum_{j:U_{ij}<0}U_{ij}$.
The smallest of these eight integers is $315828870$,
so every coefficient exceeds $0.07$. This proves cut membership.
Write $D^-,D^+$ for the full matrices with the indicated lower
and upper bounds off the diagonal and zeros on the diagonal.

\section{The graph and the quadratic maximum}

\begin{lemma}\label{lem:blocks}
For nonnegative weights $W$, the inequality $L_3(W)\le1$ is
equivalent to $c(S)\le1$ for all cuts and
\begin{equation}\label{eq:partition}
           \sum_{i=1}^3\sqrt{1-c(S_i)}\ge1
\end{equation}
for each partition into three nonempty blocks $S_1,S_2,S_3$.
\end{lemma}
\begin{proof}
The two-block tests are exactly the cut inequalities since a
nontrivial cut has cost one. On three blocks a tripod has the
form $T=\sum_i b_i\delta_{S_i}$ with arms $b_i\ge0$.
Indeed the arm at one site is half the sum of the two incident
distances minus half the opposite distance. The triangle
inequalities give nonnegativity. For positive arms and block
masses $s_i$ the objective equals
\[
 4\sum_i b_i s_i(1-s_i)=\sum_i b_i-\sum_i b_i(1-2s_i)^2.
\]
Since $\sum_i(1-2s_i)=1$, Cauchy--Schwarz gives
$Z(T)=\sum_i b_i-1/\sum_i b_i^{-1}$, attained at
$1-2s_i=b_i^{-1}/\sum_j b_j^{-1}$. These three positive
ratios sum to one, so the resulting masses are feasible.
Put $z_i=\sqrt{1-c(S_i)}$. The requirement $W\cdot T\le Z(T)$
becomes
\[
                    \Big(\sum_i b_i z_i^2\Big)
                    \Big(\sum_i b_i^{-1}\Big)\ge1 .
\]
The infimum of the left side is $(\sum_i z_i)^2$, again by
Cauchy--Schwarz and by taking $b_i=1/(z_i+\epsilon)$ as
$\epsilon\downarrow0$. Zero arms follow by continuity of $Z$.
\end{proof}

\subsection*{All partitions}
Using $B$ from~\eqref{eq:types}, set
\[
 p=(10,10,16,1,1,1,1)^\tr/40,\qquad
 W_{ij}=\frac{39999}{40000}\,4p_i p_j+\frac{B_{ij}}{5000}
                 \quad(i<j).
\]
In the same order the edge weights times $N=16000000$ are
\[
 (4015900,6374240,383990,425590,665584,614384,55999,14399).
\]
In particular they are positive. For exact enumeration identify
a subset with its integer mask $\sum_{i\in S}2^i$. Compute
$C_s=Nc(S)$ by summing the displayed integers over edges whose
endpoint bits differ in $s$. For $1\le s\le126$ one obtains
$\max_s C_s=15927601<N$. For ease of checking, complement
the cut if necessary so it omits label $6$. The following are
all the values of $C_s$ by counts in $J,L,A$, including zero
for the empty set.
\[
 \begin{array}{cc|rrr}
 |S\cap J|&|S\cap L|& |S\cap A|=0&1&2\\ \hline
 0&0&0&11967700&15903600\\
 0&1&1559961&12759681&15927601\\
 0&2&3007924&13439664&15839604\\
 0&3&4343889&14007649&15639609\\
 1&0&15359616&14578836&5766256\\
 1&1&15588409&14039649&4459089\\
 1&2&15705204&13388464&3039924\\
 1&3&15710001&12625281&1508761
 \end{array}
\]
Define
\[
 R_s=\operatorname{isqrt}\left(
          \left\lfloor K^2(N-C_s)/N\right\rfloor\right).
\]
The following loops give the complete check, with $s\mathbin{\&}t$
denoting bitwise intersection.
\[
\begin{array}{l}
 n\gets0,\quad m\gets3K\\
 \text{for }s=1,3,\ldots,125\text{ and }t=1,2,\ldots,126:\\
 \quad\text{if }s\mathbin{\&}t=0\text{ and }t<127-s-t:\\
 \qquad n\gets n+1,\quad m\gets\min(m,R_s+R_t+R_{127-s-t})\\
 \text{result}\quad n=301,\quad m=1000106140 .
\end{array}
\]
The first block contains label zero and the other masks increase,
so every unordered partition occurs once. As $R_s/K$ rounds
the radical down, Lemma~\ref{lem:blocks} gives $L_3(W)\le1$.

The minimum occurs at masks $(1,4,122)$ and $(121,2,4)$.
For a lower bound use the first partition in the order
$1,122,4$. The corresponding values of $C_s$ are $11967700$,
$14578836$ and $15359616$. Take arms $2,10/3,5$. Their reciprocals sum to one and the
maximizing block masses are $1/4,7/20,2/5$. Thus
\[
 L_3(W)\ge
 \frac{2C_1+(10/3)C_{122}+5C_4}{N(2+10/3+5-1)}
 =\frac{39999}{40000}.
\]

\subsection*{Finishing the separation}
For $\one^\tr w=0$ we have $w^\tr\delta_S w=-2(\sum_{i\in S}w_i)^2$.
The cut representation gives $w^\tr Dw\le0$. Expanding at any
law $u$ and applying this to $w=q-u$ yields
\[
        2q^\tr Dq\le4q^\tr Du-2u^\tr Du
                  \le4\max_i(D^+u)_i-2u^\tr D^-u.
\]
Use the law
\[
 u=10^{-8}(25788776,25788776,39657557,
                  1861069,1861069,1861069,3181684)^\tr .
\]
The integer products give
\begin{align*}
 10^{25}\big(4\max_i(D^+u)_i-2u^\tr D^-u\big)
       &=520076294040449071978028148,\\
 NK(W\cdot D^-)&=832139586285205752,\\
 NK(W\cdot D^+)&=832139586307947582.
\end{align*}
The first line gives $Z(D)<52.00763$. The others give
\[
 52.008<W\cdot D^-\le\frac{W\cdot D}{L_3(W)}
         \le\frac{40000}{39999}W\cdot D^+<52.0102 .
\]
Together with~\eqref{eq:dual} this proves Theorem~\ref{thm:gap}.

\subsection*{Why a common law matters}
Different marginals can dominate the normalized graph on every
cut. Take $h=(1,1,-6,1,1,1,1)^\tr/80$, $q=p+h$, and $r=p-h$.
Both $q$ and $r$ are positive probability laws. For a cut $S$,
\[
 2q^\tr\delta_S r=4\big(p(S)(1-p(S))+h(S)^2\big).
\]
Using the same $126$ masks as above gives
\[
 \min_{\varnothing\ne S\subsetneq V}
 4N\left(\frac{39999}{40000}\,2q^\tr\delta_S r-c(S)\right)=39999.
\]
Thus $2q^\tr\delta_S r$ dominates $c(S)/L_3(W)$ for all $S$.
The common-law restriction is essential to the consequence of
Theorem~\ref{thm:gap} for cuts.

\section{A conditional comparison of prices}\label{sec:prices}

We give a separate test using a transfer of mass from one donor
to several possible recipients. It uses only matrix conditions.
For comparison with the shared-price assumptions of
\cite[\S4]{Prices}, our rows are in full units, twice the half
gradients there. We use no assumptions about prices on subsets.

Fix a finite symmetric distance table $D$, a strictly positive
law $v$, a nonempty recipient set $X$, and a donor $k\notin X$.
Write $d=v_k$, $x=\min_{j\in X}v_j$, and
$F=V\setminus(X\cup\{k\})$. Identify $\Delta_X$ with the laws on
$V$ supported in $X$. In this section $d$ is a scalar.

\subsection*{Hypotheses}
At $z=v$ and at every
$z=v+t(\beta-e_k)$ with $\beta\in\Delta_X$ and $0<t<d$,
assume there is a matrix $G(z)$ of marginal prices with
\[
 G(z)z=P\one,\qquad
 G_{ij}(z)\ge2D_{ij}+f_j(z)-f_i(z)
\]
for some vector $f(z)$ and the same price $P$ throughout.
Here $e_k$ is a coordinate vector. For each fixed $t$ and
$l\in F$ assume that
\[
 a_{lj}(\beta)=G_{lj}(v)-G_{lj}(v+t(\beta-e_k)),\qquad j\in X,
\]
are continuous in $\beta$, and that at each $\beta$ at least
one $j$ with $\beta_j>0$ has $a_{lj}(\beta)\ge0$.
Here $G$ and $f$ are single-valued functions of $z$.
The hypotheses concern transfers from the chosen law $v$,
which need not maximize the quadratic form. As abstract matrix
conditions they are consistent. For example, $f=0$ and
$G_{ij}=P=2\max_{a,b}D_{ab}$ for all entries, including the
diagonal, suffice. This gives no spectral construction.

For example, the last conditions follow if $G$ is continuous on
the positive simplex, $G_{ll}=0$, and the shifted maximum
principle holds including column $l$ in row $l$. This principle
requires that for positive laws $z,y$ and each row $l$,
\[
 z_i>y_i\ \Longrightarrow\
 G_{li}(z)-G_{li}(y)\le
   \max_{j:z_j<y_j}\big(G_{lj}(z)-G_{lj}(y)\big).
\]
Indeed take $z=v+\epsilon(e_l-\beta)$, $y=v+t(\beta-e_k)$
and $i=l$ for $l\in F$. The left side is zero and the maximum
runs over the support of $\beta$. Let $\epsilon$ decrease to zero.

\begin{proposition}\label{prop:recipient}
Under the hypotheses above, for each $\alpha\in\Delta_X$ and
$g=D(\alpha-e_k)$ one has
\begin{equation}\label{eq:recipient}
 P\ge 2v^\tr Dv+2xd\left(v^\tr g+\min_{j\in X}g_j\right).
\end{equation}
\end{proposition}
\begin{proof}
At any allowed law $z$ put
\[
 E_{ij}=G_{ij}-2D_{ij}-f_j+f_i,\quad h=Ez,\quad
 \kappa(z)=P-2z^\tr Dz .
\]
Then $E\ge0$, $z^\tr Ez=\kappa(z)$, and multiplying the definition
of $E$ by $z$ gives $f_i=2(Dz)_i+h_i+z^\tr f-P$. Hence
\begin{equation}\label{eq:rows}
 G_{lj}(z)=2D_{lj}+2((Dz)_j-(Dz)_l)+E_{lj}(z)+h_j(z)-h_l(z).
\end{equation}

Fix $0<t<d$ and let $r_l=v_l$ on $F$ and zero elsewhere.
We first choose a law $\beta\in\Delta_X$ together with a
nonnegative matrix $A$ supported on $F\times X$ with row sums
$r$. Write
\[
 b=A^\tr\one,\quad u=\beta-e_k,\quad y=v+tu,\quad q=y-r+b .
\]
Since $r\le y$, $q$ is a law. We require
\begin{equation}\label{eq:choice}
 A_{lj}>0\ \Longrightarrow\ a_{lj}(\beta)\ge0,\qquad
 \beta^\tr D(v+q)=\max_{j\in X}(D(v+q))_j .
\end{equation}
For $\rho>0$ and variable $\beta$ distribute each row total $r_l$
in proportion to $\beta_j(\rho+a_{lj}(\beta))_+$ on $X$, where
$s_+=\max(s,0)$. The support assumption makes the denominator
positive. This gives continuous $A$ and $q$ as functions of
$\beta$. Map $\beta$ to the nearest point of $\Delta_X$ to
$\beta+D(v+q)$ in Euclidean norm. Projection onto this closed
convex set is continuous. At a Brouwer fixed point,
$(\gamma-\beta)^\tr D(v+q)\le0$ for every $\gamma\in\Delta_X$,
by differentiating squared distance along the segment to $\gamma$.
This proves the maximizing property. As $\rho\downarrow0$ take
a convergent subsequence of fixed points and matrices, possible
by compactness of the simplex and the fixed row-sum constraints. Any entry
with limiting $a_{lj}<0$ eventually vanishes. Both requirements
in~\eqref{eq:choice} follow.

Multiply the comparisons $G_{lj}(v)\ge G_{lj}(y)$ by the
corresponding $A_{lj}$ and sum. By~\eqref{eq:rows}, discarding
$-\sum A_{lj}E_{lj}(y)-b^\tr h(y)\le0$ gives
\[
 2t(b-r)^\tr Du\le
   \sum_{l,j} A_{lj}E_{lj}(v)+(b-r)^\tr h(v)+r^\tr h(y).
\]
The last term is at most $\kappa(y)$ since $r\le y$.
In the first two terms the coefficient of $v_i v_j E_{ij}(v)$ is
\[
                    \frac{A_{ij}}{v_i v_j}+\frac{b_i-r_i}{v_i}.
\]
On rows $i\in F$ it is at most $1/x-1$, since $A_{ij}\le v_i$
and positive entries have $j\in X$. On rows $i\in X$ it is
$b_i/v_i\le(1-x)/x$ since $b_i\le\sum_l r_l\le1-d-|X|x$.
On row $k$ it is zero. The first two terms are therefore bounded
by $(1/x-1)\kappa(v)$.

Substitute $\kappa(y)=\kappa(v)-4t v^\tr Du-2t^2u^\tr Du$ and
use $v+q=2v+tu+b-r$. The result is
\[
 \kappa(v)\ge 2xt(v+q)^\tr Du\ge 2xt(v+q)^\tr g ,
\]
where the second inequality follows from~\eqref{eq:choice}
by testing $\alpha$. All mass of $q$ except $d-t$ at $k$
lies in $X$. Thus $q^\tr g\ge(d-t)g_k+(1-d+t)\min_{j\in X}g_j$.
Letting $t\uparrow d$ proves~\eqref{eq:recipient} without any
boundary assumption on the matrices.
\end{proof}

\subsection*{Application to the seven sites}
Use $X=J\cup L$, $k=6$, $F=A$ and
\[
 v=(2580,2580,3965,186,186,186,317)^\tr/10000,\qquad
 \alpha=(0,0,49,17,17,17,0)^\tr/100 .
\]
Here $x=v_3$ and $d=v_6$. The lower vector
$g^-=D^-\alpha-D^+e_6$ is constant on each group.
Its four values in order $A,J,L,C$, multiplied by $10^{11}$, are
\[
             (-367504054412,269550097191,266007959609,2130972782483).
\]
Consequently the hypotheses of Proposition~\ref{prop:recipient}
would force
\begin{align*}
 P&\ge2v^\tr D^-v+2v_3v_6\big(v^\tr g^-+g^-_3\big)\\
  &=\frac{5201075670258486877859072}{10^{23}}
     >52.0107>\frac{W\cdot D}{L_3(W)} .
\end{align*}
The price comparison uses only the distance intervals and
the single lower test for $L_3(W)$, independently of the cut
decomposition and the enumeration of partitions.
All bounds scale with the distances and prices. This excludes
a violation for this particular graph on any positive multiple
of this table under the stated hypotheses. We have neither
verified the hypotheses for tensor spectral points nor bounded
the score of this graph on all possible wire tables. The
three-block question remains open here.

\section*{Reproducing the calculations}
The ancillary file \texttt{anc/check.py} checks the coordinates,
cut coefficients, all partitions, the lower tripod test and the
rational bounds on the three quantities. Run
\texttt{python3 -B anc/check.py} with Python 3.10 or later and
assertions enabled. It uses only the standard library. The finite
calculations in the proof require no numerical optimization.

\section*{Research process}
Josh Winters directed this research. AI agents developed the
mathematical arguments, wrote and tested code, and prepared the
manuscript using OpenAI Codex. GPT-6.3 Astra, Claude Fable 5.2 and Claude
Opus 5.5 reviewed drafts. AI agents revised the proofs and
checked the calculations. The finite inequalities use exact
rational calculations. No formal verification or human understanding
or verification of the mathematics is claimed.

\end{document}